\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{indentfirst}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage[
  colorlinks=true,
  hyperfootnotes=false,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={A note of the Gorenstein symmetry conjecture (II)},
  pdfauthor={Qiyue Tang}
]{hyperref}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                

\theoremstyle{definition}
\newtheorem{setup}[theorem]{Set-up}               

\theoremstyle{remark}

\providecommand{\field}{k} 
\providecommand{\Her}{H} 
\providecommand{\Base}{R} 
\providecommand{\ExtAlg}{A} 
\providecommand{\Cat}{\mathcal K} 
\providecommand{\Tcat}{\mathcal T} 
\providecommand{\Wcat}{\mathcal W} 
\providecommand{\Fun}{F} 
\providecommand{\Lfun}{L} 
\providecommand{\Gfun}{G} 
\providecommand{\Ddual}{D} 
\providecommand{\Db}{\mathsf D^{\mathrm b}} 
\providecommand{\modu}{\operatorname{mod}} 
\providecommand{\per}{\operatorname{per}} 
\providecommand{\thick}{\operatorname{thick}} 
\providecommand{\RHom}{\operatorname{\mathbf R Hom}} 
\providecommand{\idim}{\operatorname{id}} 

\title{A note of the Gorenstein symmetry conjecture (II)}
\author{Qiyue Tang}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We prove the Gorenstein symmetry conjecture for every finite-dimensional split square-zero extension of an algebra derived equivalent, over the ground field, to a finite-dimensional hereditary algebra.
\end{abstract}

\begingroup
\color{blue}
\section*{AI use and scholarly credit}
The mathematical arguments were developed using GPT-6-Astra through Codex and Pharos. OpenAI Codex was used to review the source proofs and prepare this manuscript.

By posting this manuscript on this platform, I do not seek to assert ownership of the results or claim priority. I welcome anyone interested in preparing a finished account or checking the arguments; the eventual scholarly credit should go to those who undertake that work.
\par
\endgroup

\section{Introduction}\label{sec:01-introduction}

Self-injective algebras and algebras of finite global dimension have finite injective dimension on both sides. The Gorenstein symmetry conjecture asks whether finiteness on one side alone forces finiteness on the other. It is recorded among the homological conjectures for Artin algebras by Auslander, Reiten and Smal\o\ \cite[p.~410, Conjecture~(13)]{ARS95}. For a finite-dimensional algebra $\ExtAlg$ over a field $\field$, the assertion is
\[
 \idim(\ExtAlg_{\ExtAlg})<\infty
 \quad\Longleftrightarrow\quad
 \idim({}_{\ExtAlg}\ExtAlg)<\infty,
\]
where $\idim$ denotes injective dimension and the subscripts specify the side of the regular module.

Derived decompositions provide reductions of this conjecture. Han and Qin prove its invariance under derived equivalence \cite[Corollary~7]{HQ14} and a transfer theorem for $2$-recollements \cite[Proposition~5]{HQ14}. A $2$-recollement has four layers of triangle functors, every three consecutive layers forming a recollement. Trivial extensions provide a different setting: their homological dimensions can be studied through a single derived tensor endofunctor.

A split square-zero extension of an algebra $\Base$ by a $\field$-central bimodule $M$ is the algebra $\Base\ltimes M$ on $\Base\oplus M$ with multiplication $(r,m)(s,n)=(rs,rn+ms)$. Minamoto and Yamaura describe its homological dimensions by iterated derived tensor and Hom functors \cite{MY17}. Their later criterion identifies the Iwanaga--Gorenstein property with an invertible restriction of the derived tensor functor to an admissible subcategory and a uniformly vanishing power on its right perpendicular \cite{MY19}. An Iwanaga--Gorenstein algebra has finite injective dimension on both sides. Starting from one finite side, the remaining task is to construct that subcategory and its adjoints.

Kostas also studies Gorensteinness of cleft extensions under perfectness
and nilpotence conditions on the associated tensor functor \cite{Kostas}.
Here the tensor functor may retain a nonzero invertible part.
Write $\modu\Base$ for finite right $\Base$-modules and
$\Db(\modu\Base)$ for their bounded derived category. An algebra is hereditary if its global dimension is at most one. We prove the
following theorem in Section~\ref{sec:04-extensions}.

\begin{theorem}\label{thm:introduction-extension}
Let $\field$ be any field and let $\Base$ be a nonzero finite-dimensional $\field$-algebra admitting a $\field$-linear triangle equivalence
\[
\Db(\modu\Base)\simeq\Db(\modu\Her)
\]
with a finite-dimensional hereditary $\field$-algebra $\Her$. For every finite-dimensional $\field$-central $\Base$-bimodule $M$, the algebra $\ExtAlg=\Base\ltimes M$ satisfies
\[
\idim(\ExtAlg_{\ExtAlg})<\infty
\quad\Longleftrightarrow\quad
\idim({}_{\ExtAlg}\ExtAlg)<\infty.
\]
\end{theorem}

The correspondence between thick subcategories of a hereditary derived
category and wide subcategories of its module category is classical;
see \cite[Theorem 6.4.1]{Br}. We prove a stabilization theorem for a
$\field$-linear exact endofunctor $\Fun$ of $\Db(\modu\Her)$. If $\Fun$
preserves all morphisms from a sufficiently deep thick image to every
ambient object, its thick images stabilize. The stabilized image has
both inclusion adjoints, and a single power of $\Fun$ annihilates its
right perpendicular. The proof uses finite-length hearts, relative Serre
duality and their Ext graphs, then applies Minamoto--Yamaura over
$\Base$ and $M$.

\section{Notation and conventions}\label{sec:02-notation}

\begin{setup}\label{setup:standing}
The ground field $\field$ is arbitrary. A bimodule is $\field$-central when its two scalar actions coincide. Algebras are nonzero finite-dimensional
associative unital $\field$-algebras, and bimodules are finite-dimensional and
$\field$-central. Unless a side is displayed, modules are right modules.
The category $\modu\Base$ consists of finite-dimensional right $\Base$-modules,
and $\Db(\modu\Base)$ is its bounded derived category with cohomological grading: $d_X^n:X^n\to X^{n+1}$, $H^n(X)=\ker d_X^n/\operatorname{im}d_X^{n-1}$, and $X[1]^n=X^{n+1}$ with differential $-d_X^{n+1}$. We write $\Ddual=\operatorname{Hom}_{\field}(-,\field)$ and
$\per(\Base)=K^{\mathrm b}(\operatorname{proj}\Base)$ for the bounded homotopy category of finite projective right modules. Derived tensor and derived Hom are computed by projective or injective resolutions in the corresponding variables.
\end{setup}

For an object or a collection of objects in a triangulated category,
$\thick(-)$ is the smallest full triangulated subcategory containing it and
closed under direct summands. All subcategories are understood to be full
and closed under isomorphism. For such a subcategory $\Tcat$ of a triangulated category $\Cat$,
its right perpendicular is
\[
 \Tcat^\perp=\{Y\in\Cat:
 \operatorname{Hom}_{\Cat}(X,Y[r])=0\text{ for every }X\in\Tcat,
 \ r\in\mathbb Z\}.
\]
The subcategory is admissible if its inclusion has both a left and a right
adjoint. The kernel of a functor consists of the objects it sends to zero.
An exact functor between triangulated categories means a triangle functor.

A wide subcategory of a module category is closed under kernels, cokernels,
and extensions. A length category is an abelian category in which every
object has a finite composition series. For a length heart with finitely
many simple isomorphism classes, its directed Ext graph has those classes
as vertices and an arrow $S\to T$ precisely when
$\operatorname{Ext}^1(S,T)\ne0$; loops are allowed in this definition.
For any endofunctor $F$, write $F^d$ for its $d$-fold composite for
integers $d\ge0$, with $F^0=\operatorname{Id}$.

For a finite-dimensional algebra $\Base$ and a $\Base$-bimodule $M$, the
ordinary trivial extension $\ExtAlg=\Base\ltimes M$ is the vector space
$\Base\oplus M$ with multiplication
\[
 (r,m)(s,n)=(rs,rn+ms).
\]
Thus $M$ is a square-zero ideal and the quotient map to $\Base$ has an
algebra section. 
An algebra is Iwanaga--Gorenstein if its left and right regular modules both
have finite injective dimension. Gorenstein symmetry is the assertion that
finiteness on either one of these two sides implies finiteness on the other.

The radical of an object of a length category is the intersection of its maximal subobjects, its top is the quotient by its radical, and its socle is the sum of its simple subobjects. These are taken in the indicated heart when it is a subcategory of $\modu\Her$. A projective cover is an epimorphism from a projective object with superfluous kernel; a subobject is superfluous if its sum with a proper subobject remains proper. An injective envelope is an embedding into an injective object with essential image, meaning an image meeting every nonzero subobject.

\section{Stabilization in a hereditary derived category}
\label{sec:03-stabilization}

Throughout this section, $\Her$ is a finite-dimensional hereditary
$\field$-algebra and $\Cat=\Db(\modu\Her)$. We prove stabilization for successive thick images of an exact endofunctor.

For an essentially small triangulated category $\mathcal C$, write
$K_0(\mathcal C)$ for its Grothendieck group, with the relations
$[Y]=[X]+[Z]$ for triangles $X\to Y\to Z\to X[1]$.
For an abelian category the relations instead come from short exact
sequences. On a full triangulated subcategory of $\Cat$, the Euler pairing
is the bilinear form
\[
 \chi([X],[Y])=
 \sum_{r\in\mathbb Z}(-1)^r
 \dim_{\field}\operatorname{Hom}_{\Cat}(X,Y[r]).
\]
The sum is finite. We use the same notation for the induced real bilinear
forms and for their restrictions. Connected components of a directed
graph mean components after forgetting the directions.

The following lemma records hereditary splitting and the resulting finite hearts.

\begin{lemma}\label{lem:stabilization-hearts}
Let $\Her$ be a finite-dimensional hereditary $\field$-algebra, let
$\Cat=\Db(\modu\Her)$, and let $C\in\Cat$. Set
$\Tcat=\thick_{\Cat}(C)$ and $\Wcat=\Tcat\cap\modu\Her$.
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item The standard bounded t-structure on $\Cat$ restricts to $\Tcat$,
with heart $\Wcat$. This heart is a wide length subcategory of
$\modu\Her$ and has finitely many simple objects up to isomorphism.
\item For $X,Y\in\Wcat$, the natural map
$\operatorname{Ext}^1_{\Wcat}(X,Y)\to
\operatorname{Ext}^1_{\Her}(X,Y)$ is an isomorphism.
Every subobject in $\Wcat$ of a projective object of $\Wcat$ is projective,
and every quotient in $\Wcat$ of an injective object of $\Wcat$ is injective.
\item Inclusion identifies $K_0(\Wcat)$ with $K_0(\Tcat)$.
If $S_1,\ldots,S_t$ represent the simple objects of $\Wcat$, put
\[
 \Delta_i=\operatorname{End}_{\Her}(S_i),\qquad
 d_i=\dim_{\field}\Delta_i,\qquad
 h_{ij}=\dim_{\field}\operatorname{Ext}^1_{\Her}(S_i,S_j).
\]
Here $\delta_{ij}$ is $1$ if $i=j$ and $0$ otherwise.
The classes $[S_i]$ form a basis of $K_0(\Tcat)$, the matrix of its Euler
pairing is $(\delta_{ij}d_i-h_{ij})$, and
$h_{ij}>0$ implies $h_{ij}\ge\max(d_i,d_j)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $H^q(X)$ for the $q$th cohomology module of $X$.
Heredity gives a splitting
\begin{equation}\label{eq:stabilization-splitting}
 X\simeq\bigoplus_{q\in\mathbb Z}H^q(X)[-q]
 \qquad(X\in\Cat).
\end{equation}
Indeed, in the truncation triangle at the largest nonzero cohomological
degree $q$, its connecting morphism has components in
$\operatorname{Ext}^{q-p+1}_{\Her}(H^q(X),H^p(X))$ with $p<q$.
These groups vanish, and induction gives the splitting. Thus $\Tcat$ is
closed under cohomology and standard truncations. Kernels and cokernels
of maps in $\Wcat$ are cohomology objects of their cones; extensions are
middle terms of triangles. This proves that $\Wcat$ is wide and is the
inherited heart. A strict chain of its subobjects is a strict chain of
finite-dimensional $\Her$-submodules, so its objects have finite length.

Take the finite set of $\Wcat$-composition factors of all $H^q(C)$.
The objects of $\Wcat$ with composition factors in this set form a Serre
subcategory of $\Wcat$. The cohomology long exact sequence shows that
objects of $\Tcat$ whose cohomology lies in this Serre subcategory form a
thick subcategory. It contains $C$, and hence equals $\Tcat$. Every simple
object of $\Wcat$ therefore belongs to the chosen finite set.

Fullness and extension closure identify the two groups of extensions of
degree one. If $0\to X\to P\to Y\to0$ is exact in $\Wcat$ and $P$ is
projective there, then, for $Z\in\Wcat$, the ambient exact sequence gives
\[
 \operatorname{Ext}^1_{\Her}(P,Z)\longrightarrow
 \operatorname{Ext}^1_{\Her}(X,Z)\longrightarrow
 \operatorname{Ext}^2_{\Her}(Y,Z).
\]
The outer groups vanish. Thus $X$ is projective in $\Wcat$.
If $0\to X\to I\to Y\to0$ is exact with $I$ injective in $\Wcat$,
the exact sequence
\[
 \operatorname{Ext}^1_{\Her}(Z,I)\longrightarrow
 \operatorname{Ext}^1_{\Her}(Z,Y)\longrightarrow
 \operatorname{Ext}^2_{\Her}(Z,X)
\]
proves that $Y$ is injective in $\Wcat$.

The map $[X]\mapsto\sum_q(-1)^q[H^q(X)]$ is inverse to the map on
Grothendieck groups induced by inclusion. The simple classes freely
generate the Grothendieck group of a length category, by composition
multiplicities. Distinct simple objects have no nonzero morphisms, and
each $\Delta_i$ is a finite-dimensional division ring. This gives the
Euler matrix. Finally, $\operatorname{Ext}^1_{\Her}(S_i,S_j)$ is a right
$\Delta_i$-vector space by pullback and a left $\Delta_j$-vector space
by pushout. A nonzero such space has dimension over $\field$ at least
the dimension of either division ring.
\end{proof}

The next lemma describes the part of a heart on which a nonnegative
additive function can be supported if it vanishes on nonprojective
indecomposable objects. For an object $X$ of a length category, we write
$[X:S_i]$ for the multiplicity of $S_i$ in a composition series.

\begin{lemma}\label{lem:stabilization-positive-functional}
Let $\Her$ be a finite-dimensional hereditary $\field$-algebra and let
$\Wcat\subseteq\modu\Her$ be a wide length subcategory with finitely
many simple objects up to isomorphism. Choose representatives
$S_1,\ldots,S_t$ and put
\[
 d_i=\dim_{\field}\operatorname{End}_{\Her}(S_i),\qquad
 h_{ij}=\dim_{\field}\operatorname{Ext}^1_{\Her}(S_i,S_j).
\]
Let $\lambda:K_0(\Wcat)\to\mathbb R$ be additive, nonnegative on the
simple classes, and zero on every nonprojective indecomposable object
of $\Wcat$. If $\lambda([S_i])>0$, then the connected component of $S_i$
in the directed Ext graph is an oriented line, possibly a single vertex.
Every edge $S_u\to S_v$ of this component satisfies $h_{uv}=d_u=d_v$.
The Euler quadratic form on the real span of its simple classes is
positive definite.
\end{lemma}

\begin{proof}
All radicals, tops, and socles in this proof are taken in $\Wcat$.

\emph{A bound for indecomposable projectives.}
Let $P$ be an indecomposable projective object of $\Wcat$. Its top is a
nonzero semisimple object. If that top had a nontrivial direct-sum
projection, projectivity would lift the projection along
$P\to\operatorname{top}P$ to an endomorphism of $P$.
The Fitting decomposition of a finite-length indecomposable object says
that an endomorphism is either invertible or nilpotent: the stabilized
kernel and image of a sufficiently large power give the decomposition.
Neither possibility induces a nontrivial projection on the top.
Thus $\operatorname{top}P$ is simple.

The radical of a finite-length object is superfluous: if a proper
subobject $N$ satisfied $N+\operatorname{rad}P=P$, a maximal subobject
containing $N$ would also contain $\operatorname{rad}P$, a contradiction.
Consequently $P\to\operatorname{top}P$ is a projective cover. If two
indecomposable projectives have isomorphic tops, a lift of this
isomorphism is surjective by superfluity. It splits by projectivity of
the target and is an isomorphism by indecomposability of the source.
There are therefore at most $t$ isomorphism classes of indecomposable
projectives, and their dimensions over $\field$ have a common bound.
There is at least one such object here, since $\lambda([S_i])>0$ forces
$S_i$ to be projective.

\emph{An essential injective extension.}
Start with $J_0=S_i$. For each $\ell\ge0$ and each $v$, set
$\Delta_v=\operatorname{End}_{\Her}(S_v)$ and choose a right
$\Delta_v$-basis
$\xi_{v,1},\ldots,\xi_{v,e_{v,\ell}}$ of
$\operatorname{Ext}^1_{\Her}(S_v,J_\ell)$, where the action is pullback.
All the integers $e_{v,\ell}$ are finite. Let
$V_\ell=\bigoplus_v S_v^{\oplus e_{v,\ell}}$ and take the extension
\begin{equation}\label{eq:stabilization-universal-extension}
 0\longrightarrow J_\ell\longrightarrow J_{\ell+1}
 \longrightarrow V_\ell\longrightarrow0
\end{equation}
whose class under
$\operatorname{Ext}^1_{\Her}(V_\ell,J_\ell)\cong
\bigoplus_v\operatorname{Ext}^1_{\Her}(S_v,J_\ell)^{\oplus e_{v,\ell}}$
has components $\xi_{v,j}$. Its middle term belongs to
$\Wcat$ by extension closure. For every $v$, the connecting map is the
right $\Delta_v$-linear isomorphism
\[
 \operatorname{Hom}_{\Her}(S_v,V_\ell)
 \longrightarrow\operatorname{Ext}^1_{\Her}(S_v,J_\ell),
 \qquad (\alpha_1,\ldots,\alpha_{e_{v,\ell}})
 \longmapsto\sum_j\xi_{v,j}\alpha_j.
\]
The Hom exact sequence therefore identifies
$\operatorname{Hom}(S_v,J_\ell)$ with
$\operatorname{Hom}(S_v,J_{\ell+1})$. Every simple subobject of
$J_{\ell+1}$ lies in $J_\ell$, so induction gives
$\operatorname{soc}J_\ell=S_i$. Every nonzero subobject of a
finite-length object contains a simple subobject. Thus this socle is
essential, meaning that it meets every nonzero subobject, and $J_\ell$
is indecomposable.

Since $\lambda$ is nonnegative on all composition factors and $S_i$
occurs in $J_\ell$, we have $\lambda([J_\ell])>0$. Hence each $J_\ell$
is projective. If all $V_\ell$ were nonzero,
\eqref{eq:stabilization-universal-extension} would make the dimensions of
the $J_\ell$ strictly increase, contradicting the bound for indecomposable
projectives. At some stage $V_\ell=0$, so
$\operatorname{Ext}^1_{\Her}(S_v,J_\ell)=0$ for every $v$.
Induction on composition length, using the long exact Ext sequence in
the first variable, gives
$\operatorname{Ext}^1_{\Her}(X,J_\ell)=0$ for every $X\in\Wcat$.
Write $I_i=J_\ell$. It is an injective envelope of $S_i$, since its
socle is essential, and it is also an indecomposable projective.
Let $S_j$ be its simple top and write $I_i\simeq P_j$.

\emph{Projective and injective supports.}
Whenever the projective cover $P_u$ of $S_u$ exists, its radical is
projective. This follows from the ambient Ext exact sequence, as in
Lemma~\ref{lem:stabilization-hearts}(ii). Decompose this radical into
indecomposable projectives. Applying $\operatorname{Hom}_{\Her}(-,S_v)$
to $0\to\operatorname{rad}P_u\to P_u\to S_u\to0$ gives
\[
 \operatorname{Hom}_{\Her}(\operatorname{rad}P_u,S_v)
 \simeq\operatorname{Ext}^1_{\Her}(S_u,S_v).
\]
Here $\operatorname{Hom}(S_u,S_v)\to\operatorname{Hom}(P_u,S_v)$ is an
isomorphism because every map to a simple object factors through the
top. Since $\operatorname{Hom}(P_v,S_v)$ has dimension $d_v$, we obtain
\begin{equation}\label{eq:stabilization-projective-recurrence}
 \operatorname{rad}P_u\simeq
 \bigoplus_{v:h_{uv}>0}P_v^{\oplus m_{uv}},
 \qquad m_{uv}=h_{uv}/d_v.
\end{equation}
In particular, every cover displayed on the right exists. Along an edge
$u\to v$ reachable from $u$, the dimension of $P_v$ is strictly smaller
than that of $P_u$. Iterating this observation shows that all vertices
reachable from $u$ have projective covers and that their graph has no
directed cycle. Each nonzero $m_{uv}$ is a positive integer, since the
displayed Hom space is a vector space over $\operatorname{End}(S_v)$.
Composition multiplicities satisfy
$[P_u:S_v]=\delta_{uv}+\sum_w m_{uw}[P_w:S_v]$.
Iterating this recurrence in the finite acyclic graph gives
\[
 [P_u:S_v]=\sum_{\gamma:u\leadsto v}
                  \prod_{(p\to q)\in\gamma}m_{pq}.
\]
The sum runs over directed paths, including the empty path when $u=v$;
the empty product is one. Thus the support of $P_u$, namely the vertices
with positive composition multiplicity, is exactly the set reachable
from $u$.

The injective recurrence uses the other division-ring multiplicity. An indecomposable injective has simple socle: a projection
on a decomposable socle would extend to an endomorphism, contradicting
the same Fitting alternative. Its socle is essential by finite length.
Two injectives with the same simple socle are isomorphic, since an
extension of the identity on the socle is injective by essentiality,
splits by injectivity of the source, and is surjective by indecomposability
of the target. Write $I_v$ for the resulting injective envelope whenever
it exists. Its quotient by $S_v$ is injective, by the ambient Ext exact
sequence. Applying $\operatorname{Hom}_{\Her}(S_u,-)$ gives
\[
 \operatorname{Hom}_{\Her}(S_u,I_v/S_v)
 \simeq\operatorname{Ext}^1_{\Her}(S_u,S_v),
\]
because every map from a simple object to $I_v$ lands in its socle.
Decomposition into indecomposable injectives now yields
\begin{equation}\label{eq:stabilization-injective-recurrence}
 I_v/S_v\simeq\bigoplus_{u:h_{uv}>0}I_u^{\oplus n_{uv}},
 \qquad n_{uv}=h_{uv}/d_u.
\end{equation}
Dimensions strictly decrease when this recurrence is followed backwards
along an edge. All vertices from which $v$ is reachable have injective
envelopes, and their graph has no directed cycle. The recurrence
$[I_v:S_u]=\delta_{uv}+\sum_w n_{wv}[I_w:S_u]$ gives
\[
 [I_v:S_u]=\sum_{\gamma:u\leadsto v}
                  \prod_{(p\to q)\in\gamma}n_{pq}.
\]
Its support is the set of vertices from which $v$ is reachable.

Apply these formulas to $P_j\simeq I_i$. Their common support is both
the set reachable from $j$ and the set from which $i$ is reachable.
The projective path formula gives $[P_j:S_j]=1$. Thus
$[I_i:S_j]=1$, and the injective formula forces exactly one path from
$j$ to $i$. Every support vertex lies on this path. Any additional edge
inside the support would give a second path or a directed cycle.
An edge leaving the support would make its endpoint reachable from $j$;
an edge entering it would make its starting point reach $i$.
Both contradict the description of the support. Hence it is an entire
connected component and is an oriented line.

The injective path formula also gives $[I_i:S_i]=1$. The two equalities
$[I_i:S_j]=[P_j:S_i]=1$ show that the product of the $n$-multiplicities
along the unique path and the product of its $m$-multiplicities are both
one. Each multiplicity is a positive integer, so all equal one.
By \eqref{eq:stabilization-projective-recurrence} and
\eqref{eq:stabilization-injective-recurrence}, every edge satisfies
$h_{uv}=d_u=d_v$.
If the line has $s$ vertices, in their path order, let $d>0$ be their
common division-ring dimension. Its Euler quadratic form is
\[
 d\left(\sum_{v=1}^s x_v^2-\sum_{v=1}^{s-1}x_vx_{v+1}\right)
 =\frac d2\left(x_1^2+x_s^2+
                    \sum_{v=1}^{s-1}(x_v-x_{v+1})^2\right).
\]
This is positive for every nonzero real vector, including when $s=1$.
\end{proof}

Once the Ext graph is acyclic, a full self-embedding is already
surjective. We will use this both on components and on the full thick
subcategory.

\begin{lemma}\label{lem:stabilization-acyclic-embedding}
Let $\Her$ be a finite-dimensional hereditary $\field$-algebra, put
$\Cat=\Db(\modu\Her)$, and let $\Tcat=\thick_{\Cat}(C)$ for some
$C\in\Cat$. Suppose that the directed Ext graph of
$\Wcat=\Tcat\cap\modu\Her$ is acyclic. Then every fully faithful
$\field$-linear exact functor $J:\Tcat\to\Tcat$ is an equivalence.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:stabilization-hearts}, the heart has finitely many
simple objects. If there are none, $\Tcat=0$ and the assertion holds.
Otherwise number them $S_1,\ldots,S_t$ so that every Ext arrow points
from a smaller index to a larger one. Heredity and acyclicity give
\[
 \operatorname{Hom}_{\Cat}(S_i,S_i[r])=0\quad(r\ne0),
 \qquad
 \operatorname{Hom}_{\Cat}(S_j,S_i[r])=0\quad(j>i,\ r\in\mathbb Z).
\]
The Euler matrix on these simple classes is upper triangular, with
positive diagonal entries $\dim_{\field}\operatorname{End}(S_i)$.
It is therefore nonsingular.

Set $E_i=J(S_i)$ and $\Delta_i=\operatorname{End}_{\Cat}(E_i)$.
Full faithfulness preserves the displayed vanishings, the division
rings, and the Euler matrix. Consequently $[E_1],\ldots,[E_t]$ are
linearly independent and form a basis of
$K_0(\Tcat)\otimes_{\mathbb Z}\mathbb R$.
We show that they generate $\Tcat$ by successively removing morphisms
from $E_t,E_{t-1},\ldots,E_1$.

For $X\in\Tcat$ and a fixed index $i$, the groups
$\operatorname{Hom}_{\Cat}(E_i,X[q])$ are finite right
$\Delta_i$-vector spaces, by precomposition, and only finitely many
are nonzero. Choose bases and let $e_q$ be their dimensions over
$\Delta_i$. The basis morphisms define an evaluation triangle
\[
 \bigoplus_q E_i[-q]^{\oplus e_q}\longrightarrow X
 \longrightarrow X'\longrightarrow
 \left(\bigoplus_q E_i[-q]^{\oplus e_q}\right)[1].
\]
The first map induces an isomorphism on
$\operatorname{Hom}_{\Cat}(E_i,-[p])$ for every $p$: only the summands
with $q=p$ contribute, and their images are the chosen basis.
Thus $\operatorname{Hom}_{\Cat}(E_i,X'[p])=0$ for every $p$.
If $X$ is already right orthogonal to $E_j$ for $j>i$, then $X'$ remains
so, since all morphisms from these $E_j$ to shifts of $E_i$ vanish.

Starting at $i=t$ and proceeding downwards leaves an object $X_0$
right orthogonal to every $E_i$ in every degree. Each $H^q(X_0)$ is a
shifted direct summand by \eqref{eq:stabilization-splitting}, belongs to
$\Wcat$, and has Euler pairing zero with all $[E_i]$ on the left.
Nonsingularity of the Euler form and the basis property give
$[H^q(X_0)]=0$ in $K_0(\Wcat)\otimes\mathbb R$.
Its composition multiplicities are nonnegative, so $H^q(X_0)=0$.
Hence $X_0=0$, and the evaluation triangles put $X$ in
$\thick(E_1,\ldots,E_t)$.

The essential image of $J$ is thick. Fullness lifts morphisms whose
cones are needed, and full faithfulness lifts idempotents, which split
in $\Tcat$. Since the image contains all $E_i$, it is all of $\Tcat$.
\end{proof}

\begin{theorem}\label{thm:stabilization}
Let $\Her$ be a finite-dimensional hereditary $\field$-algebra, put
$\Cat=\Db(\modu\Her)$, and let $\Fun:\Cat\to\Cat$ be a
$\field$-linear exact functor with a left adjoint $\Lfun$ and a right
adjoint $\Gfun$. Set $\Tcat_d=\thick_{\Cat}(\Fun^d\Her)$ for $d\ge0$.
Suppose that for some integer $a\ge1$ the map induced by $\Fun$ is an
isomorphism
\[
 \operatorname{Hom}_{\Cat}(X,Y[r])
 \longrightarrow \operatorname{Hom}_{\Cat}(\Fun X,\Fun Y[r])
\]
for every $X\in\Tcat_a$, every $Y\in\Cat$, and every $r\in\mathbb Z$.
Then $\Tcat_a=\Tcat_{a+1}$. For every $b\ge a$, the inherited heart
$\Wcat_b=\Tcat_b\cap\modu\Her$ is a length category with finitely many
simple objects up to isomorphism and an acyclic directed Ext graph.
The restriction $\Fun|_{\Tcat_a}$ is an autoequivalence, the inclusion
$\Tcat_a\hookrightarrow\Cat$ has both adjoints, and
\[
 \Tcat_a^\perp=\ker\Fun^a,
 \qquad \Fun(\Tcat_a^\perp)\subseteq\Tcat_a^\perp.
\]
\end{theorem}

The hypothesis controls morphisms to every ambient target. This will
give a nondegenerate numerical subspace and relative Serre duality
before admissibility has been established.

\begin{proof}

\emph{Finite hearts and numerical detection.}
Since $\Cat=\thick_{\Cat}(\Her)$ and exact functors preserve finite
thick constructions, $\Fun^d\Cat\subseteq\Tcat_d$ for every $d$.
In particular $\Fun\Her\in\thick(\Her)$ implies
$\Tcat_{d+1}\subseteq\Tcat_d$.
For $b\ge a$, the hypothesis makes $\Fun|_{\Tcat_b}$ fully faithful.
Its essential image is thick by lifting cones and split idempotents,
and equals $\Tcat_{b+1}$ because it contains $\Fun^{b+1}\Her$ and is
contained in its thick closure. Thus
\begin{equation}\label{eq:stabilization-image-equivalence}
 \Fun:\Tcat_b\xrightarrow{\ \sim\ }\Tcat_{b+1}
 \qquad(b\ge a).
\end{equation}
Lemma~\ref{lem:stabilization-hearts} applies to each $\Tcat_d$.
Write $Q_d$ for the directed Ext graph of $\Wcat_d$; the zero heart has
the empty graph.

Let $n$ be the number of simple $\Her$-modules, let
$V_0=K_0(\Cat)\otimes_{\mathbb Z}\mathbb R$, and let
$B:V_0\to V_0$ be the linear map induced by $\Fun$.
The ambient Euler pairing is nondegenerate. Indeed, choose simple
representatives $T_1,\ldots,T_n$ and their indecomposable projective
covers $P_1,\ldots,P_n$. Then
\[
 \chi([P_i],[T_j])=
 \delta_{ij}\dim_{\field}\operatorname{End}_{\Her}(T_i).
\]
This shows that the $n$ projective classes are linearly independent,
hence form a basis of $V_0$, and proves nondegeneracy.

For $b\ge a$, let $V_b$ be the subspace of $V_0$ spanned by the classes
of all objects of $\Tcat_b$, and put $U=\operatorname{im}B^n$.
The hypothesis implies
\begin{equation}\label{eq:stabilization-euler-invariance}
 \chi(v,x)=\chi(Bv,Bx)
 \qquad(v\in V_b,\ x\in V_0).
\end{equation}
We have $BV_b\subseteq V_b$. If $Bv=0$ for $v\in V_b$, this identity
and ambient nondegeneracy give $v=0$. Finite dimensionality therefore
gives $BV_b=V_b$. Since $\Fun^bP_i\in\Tcat_b$, also
$\operatorname{im}B^b\subseteq V_b$. For
$N\ge\max(n,b)$, images of powers of $B$ have stabilized, and hence
\[
 U=\operatorname{im}B^N\subseteq V_b
   =B^NV_b\subseteq\operatorname{im}B^N=U.
\]
Thus $V_b=U$ for every $b\ge a$.

The finite-dimensional Fitting decomposition is
$V_0=U\oplus\ker B^N$ for $N\ge n$.
Iterating \eqref{eq:stabilization-euler-invariance} gives
$\chi(U,\ker B^N)=0$. A vector of $U$ left orthogonal to $U$ is
therefore left orthogonal to $V_0$ and is zero. The restriction
$\chi|_U$ is consequently nondegenerate on both sides.
We obtain the detection property
\begin{equation}\label{eq:stabilization-detection}
 \left.
 \begin{gathered}
 c\ge b\ge a,\quad X\in\Tcat_b,\\
 \operatorname{Hom}_{\Cat}(Z,X[r])=0
       \quad(Z\in\Tcat_c,\ r\in\mathbb Z)
 \end{gathered}
 \right\}\quad\Longrightarrow\quad X=0.
\end{equation}
To prove it, each cohomology module $H^q(X)$ is a shifted summand of
$X$, so has the same orthogonality. Its ambient class belongs to $U$
and pairs to zero on the left with the classes of $\Tcat_c$, which span
$U$. It is zero by nondegeneracy. A module has a nonnegative composition
vector in the ambient simple basis, so a zero class forces the module
to be zero. All cohomology modules of $X$ therefore vanish.

\emph{Relative Serre duality and a nonnegative function.}
The category $\Cat$ has a Serre autoequivalence $\mathbb S$.
Here it can be constructed directly: on finite projectives the Nakayama
functor is $P\mapsto\Ddual\operatorname{Hom}_{\Her}(P,\Her)$.
The functor $\operatorname{Hom}_{\Her}(-,\Her)$ is a duality between
finite right and left projectives, by evaluation into the double dual,
and $\Ddual$ is a duality from finite left projectives to finite right
injectives. Their composite is therefore an equivalence, which extends
to the bounded homotopy categories. Both categories
model $\Cat$, since $\Her$ has finite global dimension. The evaluation
identity for finite projectives, extended to bounded complexes, gives
the natural isomorphism
\[
 \Ddual\operatorname{Hom}_{\Cat}(X,Z)
 \simeq\operatorname{Hom}_{\Cat}(Z,\mathbb S X).
\]

Fix $b\ge a$ and choose $c\ge2b$.
For $X\in\Tcat_c$, choose $X_0\in\Tcat_b$ with
$X\simeq\Fun^{c-b}X_0$, using
\eqref{eq:stabilization-image-equivalence}, and define
$R_X=\Fun^{c-b}\mathbb S X_0$.
This object lies in $\Tcat_b$, since
$\Fun^{c-b}\Cat\subseteq\Tcat_{c-b}\subseteq\Tcat_b$.
For $Z\in\Tcat_c$, choose $Z_0\in\Tcat_b$ with $Z\simeq\Fun^{c-b}Z_0$. Iteration of the mixed Hom
isomorphisms gives natural isomorphisms
\begin{equation}\label{eq:stabilization-relative-serre}
 \begin{aligned}
 \Ddual\operatorname{Hom}_{\Cat}(X,Z)
 &\simeq\Ddual\operatorname{Hom}_{\Cat}(X_0,Z_0)\\
 &\simeq\operatorname{Hom}_{\Cat}(Z_0,\mathbb S X_0)
 \simeq\operatorname{Hom}_{\Cat}(Z,R_X).
 \end{aligned}
\end{equation}
The sources remain in $\Tcat_b$ throughout the iteration. A choice of
quasi-inverse for $\Fun^{c-b}:\Tcat_b\to\Tcat_c$ makes these
isomorphisms natural in $Z$, including shifts.

Suppose that $X$ is nonzero and indecomposable. Its endomorphism ring
is local by the finite-dimensional Fitting decomposition. Yoneda and
vector-space duality show that the functor
$\Ddual\operatorname{Hom}_{\Tcat_c}(X,-)$ also has local
endomorphism ring, and hence is indecomposable. If $R_X$ had two
nonzero direct summands, \eqref{eq:stabilization-detection} would make
the restricted Hom functor of each summand nonzero on $\Tcat_c$.
This would decompose the functor in
\eqref{eq:stabilization-relative-serre}. Thus $R_X$ is indecomposable;
it is nonzero because its Hom from $X$ is dual to
$\operatorname{End}_{\Cat}(X)$.

Now let $X\in\Wcat_c$ be indecomposable. By
\eqref{eq:stabilization-splitting}, write $R_X=Y[s]$ with a nonzero
module $Y\in\Wcat_b$ and $s\in\mathbb Z$.
The nonvanishing of $\operatorname{Hom}_{\Cat}(X,Y[s])$ forces
$s=0$ or $s=1$. If $s=0$, then for every $Z\in\Wcat_c$,
\[
 \Ddual\operatorname{Ext}^1_{\Her}(X,Z)
 \simeq\operatorname{Hom}_{\Cat}(Z[1],Y)=0.
\]
Thus $X$ is projective in $\Wcat_c$. Every nonprojective
indecomposable $X\in\Wcat_c$ therefore has $R_X=Y[1]$.
For every $r\in\mathbb Z$, \eqref{eq:stabilization-relative-serre} gives
$\dim_k\operatorname{Hom}(X,Z[r])=
\dim_k\operatorname{Hom}(Z,Y[1-r])$.
In the alternating sum, substituting $q=1-r$ changes the sign and gives
\begin{equation}\label{eq:stabilization-relative-euler}
 \chi([X],[Z])=-\chi([Z],[Y])\qquad(Z\in\Tcat_c).
\end{equation}

Number the simples of $\Wcat_b$ as $S_1,\ldots,S_t$, and use $d_i$
and $h_{ij}$ as in Lemma~\ref{lem:stabilization-hearts}.
Let $C_b=(\delta_{ij}d_i-h_{ij})$ be their Euler matrix.
Let $w\in\mathbb R^t$ have entry one at each vertex lying on a
directed cycle of $Q_b$, including a loop, and entry zero elsewhere.
Every such vertex has an incoming and an outgoing edge within this
set. The inequality $h_{ij}\ge\max(d_i,d_j)$ on an edge implies
\[
 C_bw\le0,\qquad C_b^{\mathsf T}w\le0
\]
coordinatewise; outside the set the diagonal contributes zero.
Let $z\in U$ be the ambient class of the direct sum of the simple
objects selected by $w$, and define
$\lambda([X])=-\chi([X],z)$ for $X\in\Wcat_b$.
This is an additive function nonnegative on all such modules.

For nonprojective indecomposable $X\in\Wcat_c$, take $Y$ from
\eqref{eq:stabilization-relative-euler}. The classes of $\Tcat_c$
span $U$, so the equality extends linearly to $[Z]=z$.
If $x,y\in\mathbb Z_{\ge0}^t$ are the $\Wcat_b$-composition vectors
of $X,Y$, it becomes
\[
 x^{\mathsf T}C_bw=-w^{\mathsf T}C_by.
\]
The left side is nonpositive and the right side nonnegative. Both are
zero, so $\lambda([X])=0$.
If $Q_b$ has a directed cycle, $z$ is the nonzero ambient class of a
module. Nondegeneracy of $\chi|_U$ and the spanning of $U$ by the
$\Wcat_c$-simple classes show that $\lambda$ is nonzero on one of
these classes. Its nonnegativity makes that value strictly positive.

\emph{Orthogonal components and absence of cycles.}
For any of the finite hearts under consideration, positive definiteness
of its Euler quadratic form excludes a directed cycle. Indeed, let
$I$ be the vertices of a directed cycle without repeated vertices
except the endpoint, and let $u$ be their indicator vector. Then
\begin{equation}\label{eq:stabilization-cycle-test}
 \chi(u,u)=\sum_{i\in I}d_i-\sum_{i,j\in I}h_{ij}\le0.
\end{equation}
The selected edge leaving $i$ contributes at least $d_i$; all additional
Ext terms only decrease the expression. This also covers a loop.

Let $Q_b$ have $\nu$ connected components. For each component, take the
objects of $\Wcat_b$ whose composition factors lie in it, and let
$\mathcal K_i$ be the corresponding full subcategory of $\Tcat_b$
whose cohomology lies there. Objects supported on distinct components
have zero Hom and zero Ext of degree one. This follows by induction on
their composition lengths from the assertion for simple objects and
the ambient long exact sequences. Extensions across components split.
Induction on length therefore decomposes each heart object into its
component parts, and \eqref{eq:stabilization-splitting} gives an
orthogonal decomposition
\[
 \Tcat_b=\mathcal K_1\oplus\cdots\oplus\mathcal K_\nu.
\]
Here orthogonality means vanishing of all morphisms between distinct
factors in all degrees. Each factor is thick and is generated by the
finite sum of its simple objects. It has no further nonzero orthogonal
decomposition: each simple is indecomposable, a nonzero Ext edge forces
its endpoints into the same factor, and the simples generate.

Let $U_i\subseteq V_0$ be the ambient span of the classes of
$\mathcal K_i$. It is nonzero because it contains a nonzero module
class. The $U_i$ are pairwise Euler-orthogonal in both directions and
sum to $U$. Their sum is direct. In fact, a relation
$\sum_i u_i=0$ implies that $u_j$ pairs to zero with $U_j$, by pairing
the relation with $U_j$. It already pairs to zero with every other
$U_i$, so nondegeneracy on $U$ gives $u_j=0$.
The same argument proves that each $\chi|_{U_i}$ is nondegenerate.

Decompose $\Tcat_c$ into the analogous factors
$\mathcal K'_1,\ldots,\mathcal K'_\nu$.
There are exactly $\nu$ of them, because the equivalence
$\Fun^{c-b}:\Tcat_b\to\Tcat_c$ preserves the indecomposable orthogonal
factors just characterized. Write $\sigma$ for its bijection of factor
indices, so that $\Fun^{c-b}$ restricts to an equivalence
$\mathcal K_i\to\mathcal K'_{\sigma(i)}$.

The actual inclusion $\Wcat_c\subseteq\Wcat_b$ gives another map
of components. A $\Wcat_c$-simple is indecomposable as a
$\Her$-module: its endomorphism ring is a division ring and
idempotent decompositions would lie in the wide subcategory.
It therefore lies in one component of $\Wcat_b$.
An Ext edge in $Q_c$ can only join two simples lying in the same
component of $Q_b$. Denote the resulting map of component indices
by $\rho$, so $\mathcal K'_j\subseteq\mathcal K_{\rho(j)}$.
If $\rho$ omitted a component, all classes of $\Tcat_c$ would lie
in a proper direct sum of the $U_i$. They instead span $U$, so
$\rho$ is surjective. Both component sets have $\nu$ elements, hence
$\rho$ is a bijection. Thus $\pi=\rho\circ\sigma$ is a permutation,
and $\Fun^{c-b}$, regarded as an endofunctor of $\Tcat_b$, restricts to
fully faithful functors
\[
 \mathcal K_i\longrightarrow\mathcal K_{\pi(i)}.
\]

Consider a component $\mathcal K'_j$ whose Euler quadratic form is
positive definite. For $i=\sigma^{-1}(j)$, the equivalence to this
component makes the Euler form of $\mathcal K_i$ positive definite.
By \eqref{eq:stabilization-cycle-test}, its heart has acyclic Ext graph.
Iterate $\Fun^{c-b}$ around the finite $\pi$-cycle through $i$.
This gives a fully faithful exact endofunctor of $\mathcal K_i$,
which is an equivalence by
Lemma~\ref{lem:stabilization-acyclic-embedding}.
The last functor in this composition is essentially surjective because
its image contains the image of the composition. It is therefore an
equivalence. Composing with its inverse makes the preceding composition
an equivalence, and repeating proves that every functor around this
cycle is an equivalence. In particular the target
$\mathcal K_{\pi(i)}=\mathcal K_{\rho(j)}$ has positive definite
Euler form and acyclic Ext graph.

Suppose now that $Q_b$ has a directed cycle. The function $\lambda$
constructed above restricts to a nonnegative additive function on
$K_0(\Wcat_c)$, vanishes on every nonprojective indecomposable, and
is positive on some simple object. By
Lemma~\ref{lem:stabilization-positive-functional}, that simple belongs
to a component $\mathcal K'_j$ with positive definite Euler form.
The preceding paragraph puts it, under actual inclusion, in an
acyclic component $\mathcal K_{\rho(j)}$ of $Q_b$.
But $z$ is supported on vertices lying on cycles of $Q_b$, and hence
has no component in $\mathcal K_{\rho(j)}$.
Orthogonality of the components forces $\lambda$ to vanish on every
module of this factor, contradicting its positive value on the chosen
simple. Thus $Q_b$ is acyclic for every $b\ge a$.

\emph{Stabilization and the adjoints.}
Apply Lemma~\ref{lem:stabilization-acyclic-embedding} to
$\Fun|_{\Tcat_a}$, viewed as a fully faithful endofunctor of
$\Tcat_a$. Its image is $\Tcat_{a+1}$ by
\eqref{eq:stabilization-image-equivalence}. Hence
$\Tcat_a=\Tcat_{a+1}$ and $E=\Fun|_{\Tcat_a}$ is an autoequivalence.
The finite-heart conclusion came from
Lemma~\ref{lem:stabilization-hearts}, and the component argument proves
the asserted acyclicity for every $b\ge a$.

Let $\iota:\Tcat_a\hookrightarrow\Cat$ be inclusion.
For $Z\in\Tcat_a$ and $X\in\Cat$, iterating the hypothesis $a$ times
gives natural isomorphisms
\[
 \operatorname{Hom}_{\Cat}(\iota Z,X)
 \simeq\operatorname{Hom}_{\Cat}(\Fun^a Z,\Fun^a X)
 \simeq\operatorname{Hom}_{\Tcat_a}(Z,E^{-a}\Fun^a X).
\]
The object $\Fun^aX$ lies in $\Tcat_a$, so
$\iota^!(X)=E^{-a}\Fun^aX$ defines a right adjoint of $\iota$.
Complete its counit to a triangle
\[
 \iota\iota^!X\longrightarrow X\longrightarrow O_X
 \longrightarrow\iota\iota^!X[1].
\]
Adjunction and full faithfulness of $\iota$ imply that the first map
induces an isomorphism on Hom from every object of $\Tcat_a$ in
every degree. Thus $O_X\in\Tcat_a^\perp$.
If $X$ is left orthogonal in all degrees to $\Tcat_a^\perp$, then
$X\to O_X$ is zero. Applying $\operatorname{Hom}_{\Cat}(X,-)$ to
the triangle lifts $1_X$ to a map $X\to\iota\iota^!X$, exhibiting $X$
as a retract of $\iota\iota^!X$. This proves
\[
 \{X\in\Cat:\operatorname{Hom}_{\Cat}(X,O[q])=0
       \text{ for all }O\in\Tcat_a^\perp,\ q\in\mathbb Z\}
 =\Tcat_a.
\]

By adjunction, $X\in\Tcat_a^\perp$ if and only if $\iota^!X=0$:
in the forward direction one may take $Z=\iota^!X$ to make its identity
vanish. Since $E$ is an equivalence, this is equivalent to
$\Fun^aX=0$. Consequently $\Tcat_a^\perp=\ker\Fun^a$.
For such $X$, $\Fun^a(\Fun X)=\Fun(\Fun^aX)=0$, which proves
$\Fun(\Tcat_a^\perp)\subseteq\Tcat_a^\perp$.

Finally $\Lfun^a$ is left adjoint to $\Fun^a$.
For $O\in\Tcat_a^\perp$ and every $q\in\mathbb Z$,
\[
 \operatorname{Hom}_{\Cat}(\Lfun^aX,O[q])
 \simeq\operatorname{Hom}_{\Cat}(X,\Fun^aO[q])=0.
\]
The preceding characterization of the left perpendicular therefore
places $\Lfun^aX$ in $\Tcat_a$.
For $Y\in\Tcat_a$, we obtain natural isomorphisms
\[
 \begin{aligned}
 \operatorname{Hom}_{\Tcat_a}(E^a\Lfun^aX,Y)
 &\simeq\operatorname{Hom}_{\Tcat_a}(\Lfun^aX,E^{-a}Y)\\
 &\simeq\operatorname{Hom}_{\Cat}(X,\Fun^a(E^{-a}Y))
 \simeq\operatorname{Hom}_{\Cat}(X,\iota Y).
 \end{aligned}
\]
Thus $\iota^*(X)=E^a\Lfun^aX$ is a left adjoint of $\iota$.
When $\Tcat_a=0$, the same formulas give the zero inclusion adjoints.
\end{proof}

\section{Ordinary trivial extensions}\label{sec:04-extensions}

We retain the conventions of Section~\ref{sec:02-notation}. We apply
Theorem~\ref{thm:stabilization} to the derived tensor functor of an ordinary
bimodule. The two results of Minamoto--Yamaura below connect this functor to
the injective dimensions of the trivial extension.

The first is the finite-global-dimension specialization of
\cite[Theorem~5.10 and Corollary~2.10]{MY17}.
\begin{proposition}[Minamoto--Yamaura]\label{prop:one-sided-interface}
Let $\Base$ have finite global dimension and let $M$ be a $\Base$-bimodule.
On $\Db(\modu\Base)$ put
$\Fun_{\Base}=-\otimes_{\Base}^{\mathbf L}M$ and
$\Gfun_{\Base}=\RHom_{\Base}(M,-)$, and write
$\eta:\operatorname{Id}\to\Gfun_{\Base}\Fun_{\Base}$ for their
adjunction unit. If $\idim((\Base\ltimes M)_{\Base\ltimes M})<\infty$,
then $\Gfun_{\Base}^a(\eta_{\Base})$ is an isomorphism for all sufficiently
large integers $a$.
\end{proposition}

Here the component $\eta_{\Base}$ is the derived left-action map
\[
 \Base\longrightarrow\RHom_{\Base}(M,M),
 \qquad r\longmapsto(m\longmapsto rm).
\]

The second result is
\cite[Definition~4.3 and Theorem~4.10, $(2)\Rightarrow(1)$]{MY19}.
Finite global dimension makes $\Base$ Iwanaga--Gorenstein and identifies
$\per(\Base)$ with $\Db(\modu\Base)$; it also gives finite projective
dimension to $M$ on each side, as required there.
\begin{proposition}[Minamoto--Yamaura]\label{prop:two-sided-interface}
Let $\Base$ have finite global dimension, let $M$ be a $\Base$-bimodule,
and put $\Fun_{\Base}=-\otimes_{\Base}^{\mathbf L}M$ on
$\Db(\modu\Base)$. Suppose that an admissible thick subcategory $\Tcat$
has the following properties: $\Fun_{\Base}$ restricts to an autoequivalence
of $\Tcat$, preserves $\Tcat^\perp$, and
$\Fun_{\Base}^a(\Tcat^\perp)=0$ for some integer $a\ge1$.
Then $\Base\ltimes M$ is Iwanaga--Gorenstein.
\end{proposition}

We apply these propositions over $\Base$, using
Theorem~\ref{thm:stabilization} after transport to the hereditary category.

\begin{proof}[Proof of Theorem~\ref{thm:introduction-extension}]
\noindent\emph{Finite global dimension of the base.}
Put $\mathcal D=\Db(\modu\Base)$ and
$\Cat=\Db(\modu\Her)$, and fix a $\field$-linear triangle equivalence
$\Psi:\mathcal D\to\Cat$. Let $S_1,\ldots,S_t$ represent the simple
right $\Base$-modules. There are integers $u\le v$ such that the
cohomology of each $\Psi S_i$ is concentrated in degrees $u,\ldots,v$.
Heredity gives the decomposition
\[
 \Psi S_i\simeq\bigoplus_{p=u}^{v}H^p(\Psi S_i)[-p].
\]
Indeed, the connecting morphisms of the truncation triangles lie in
extension groups of degree at least two and hence vanish. Between the
summands in degrees $p$ and $q$, a morphism to a shift by $j$ lies in
an extension group over $\Her$ of degree $j+p-q$. Consequently, if
$N=v-u+1$, then
\[
 \operatorname{Ext}_{\Base}^{j}(S_i,S_\ell)
 \cong\operatorname{Hom}_{\Cat}(\Psi S_i,\Psi S_\ell[j])=0
 \qquad(j>N,\ 1\le i,\ell\le t).
\]
Induction on composition length in each variable gives
$\operatorname{Ext}_{\Base}^{N+1}(U,V)=0$ for all finite-dimensional
right modules $U,V$. To see that this bounds projective dimensions, take
the first $N$ steps of a resolution of $U$ by finite projectives, and let
$Z$ be its $N$th syzygy. Dimension shifting gives
$\operatorname{Ext}_{\Base}^1(Z,V)=0$ for all such $V$. In particular,
the kernel of a finite projective cover of $Z$ gives a split cover, so
$Z$ is projective. Hence every finite right module has projective
dimension at most $N$. Duality gives
\[
 \operatorname{Ext}_{\Base^{\mathrm{op}}}^{j}(U',V')
 \cong\operatorname{Ext}_{\Base}^{j}(\Ddual V',\Ddual U')
\]
for finite left $\Base$-modules $U',V'$. The same argument bounds their
projective dimensions by $N$. Thus $\Base$ has finite global dimension
on both sides, and $\mathcal D=\per(\Base)=\thick(\Base)$.

\smallskip
\noindent\emph{Both adjoints of the tensor functor.}
Use $\Fun_{\Base}$, $\Gfun_{\Base}$, and their adjunction unit $\eta$
as in Proposition~\ref{prop:one-sided-interface}. These functors preserve
$\mathcal D$: derived tensor can be computed on bounded complexes of
finite projectives, and derived Hom on bounded complexes of finite
injectives. The right $\Base$-action on $\operatorname{Hom}_{\Base}(M,I)$
is $(f\cdot r)(m)=f(rm)$, using the left action on $M$. Thus the usual
tensor--Hom adjunction gives $\Fun_{\Base}\dashv\Gfun_{\Base}$
on $\mathcal D$.

For the left adjoint, let
$\mathbb S_{\Base}=-\otimes_{\Base}^{\mathbf L}\Ddual\Base$.
On finite projectives this is the Nakayama equivalence to finite injectives:
$P\otimes_{\Base}\Ddual\Base\cong
\Ddual\operatorname{Hom}_{\Base}(P,\Base)$.
Since bounded complexes of either projectives or injectives model
$\mathcal D$, it induces an autoequivalence. Finite-projective evaluation,
applied to the Hom complexes, gives natural isomorphisms
\[
 \Ddual\operatorname{Hom}_{\mathcal D}(X,Y)
 \cong\operatorname{Hom}_{\mathcal D}(Y,\mathbb S_{\Base}X)
 \qquad(X,Y\in\mathcal D).
\]
Define
$\Lfun_{\Base}=\mathbb S_{\Base}^{-1}\Gfun_{\Base}\mathbb S_{\Base}$.
Then
\[
 \begin{aligned}
 \operatorname{Hom}_{\mathcal D}(\Lfun_{\Base}X,Y)
 &\cong\Ddual\operatorname{Hom}_{\mathcal D}
       (Y,\Gfun_{\Base}\mathbb S_{\Base}X)\\
 &\cong\Ddual\operatorname{Hom}_{\mathcal D}
       (\Fun_{\Base}Y,\mathbb S_{\Base}X)\\
 &\cong\operatorname{Hom}_{\mathcal D}(X,\Fun_{\Base}Y).
 \end{aligned}
\]
These isomorphisms establish $\Lfun_{\Base}\dashv\Fun_{\Base}$.

\smallskip
\noindent\emph{Morphisms from the thick image.}
Assume $\idim(\ExtAlg_{\ExtAlg})<\infty$. By
Proposition~\ref{prop:one-sided-interface}, choose an integer $a\ge1$
such that $\Gfun_{\Base}^a(\eta_{\Base})$ is invertible. The objects
$Y\in\mathcal D$ for which
\[
 \Gfun_{\Base}^a(\eta_Y):
 \Gfun_{\Base}^aY\longrightarrow
 \Gfun_{\Base}^{a+1}\Fun_{\Base}Y
\]
is invertible form a thick subcategory. Closure under shifts and direct
summands follows from naturality and additivity; closure under triangles
follows by applying the two exact functors to a triangle and using its
long exact Hom sequences. This subcategory contains $\Base$, so it is
all of $\mathcal D$.

Iterated adjunction therefore shows, for every $Y\in\mathcal D$ and
$r\in\mathbb Z$, that composition with $\eta_{Y[r]}$ induces an
isomorphism
\[
 \operatorname{Hom}_{\mathcal D}(\Fun_{\Base}^a\Base,Y[r])
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\mathcal D}
   (\Fun_{\Base}^a\Base,\Gfun_{\Base}\Fun_{\Base}Y[r]).
\]
Under adjunction this is the map
\[
 \operatorname{Hom}_{\mathcal D}(\Fun_{\Base}^a\Base,Y[r])
 \longrightarrow
 \operatorname{Hom}_{\mathcal D}
   (\Fun_{\Base}^{a+1}\Base,\Fun_{\Base}Y[r])
\]
induced by $\Fun_{\Base}$. More explicitly, for a morphism
$f:X\to Y[r]$, the adjoint of $\Fun_{\Base}f$ is
$\Gfun_{\Base}\Fun_{\Base}(f)\eta_X=\eta_{Y[r]}f$.

For fixed $Y$, the objects $X$ for which these maps are isomorphisms for
all $r$ form a thick subcategory: long exact Hom sequences give closure
under triangles, and the maps respect shifts and summands. It contains
$\Fun_{\Base}^a\Base$. Since $Y$ was arbitrary, we have proved
\begin{equation}\label{eq:extensions-morphism-preservation}
 \operatorname{Hom}_{\mathcal D}(X,Y[r])
 \xrightarrow{\ \Fun_{\Base}\ }
 \operatorname{Hom}_{\mathcal D}(\Fun_{\Base}X,\Fun_{\Base}Y[r])
 \quad\text{is an isomorphism}
\end{equation}
for every $X\in\thick(\Fun_{\Base}^a\Base)$, every
$Y\in\mathcal D$, and every $r\in\mathbb Z$.

\smallskip
\noindent\emph{Stabilization and the two-sided conclusion.}
Choose a quasi-inverse $\Psi^{-1}$ and transport the three functors by
\[
 \Fun=\Psi\Fun_{\Base}\Psi^{-1},\qquad
 \Lfun=\Psi\Lfun_{\Base}\Psi^{-1},\qquad
 \Gfun=\Psi\Gfun_{\Base}\Psi^{-1}.
\]
They are $\field$-linear exact functors on $\Cat$ with
$\Lfun\dashv\Fun\dashv\Gfun$. Both $\Psi\Base$ and $\Her$ generate
$\Cat$ as a thick subcategory. Exact functors preserve shifts, triangles,
and retracts; applying $\Fun^d$ to the finite thick constructions
expressing each generator in terms of the other gives
\[
 \thick_{\Cat}(\Fun^d\Psi\Base)
 =\thick_{\Cat}(\Fun^d\Her)
 \qquad(d\ge0).
\]
Set $\Tcat_d=\thick_{\Cat}(\Fun^d\Her)$. Equation
\eqref{eq:extensions-morphism-preservation} transports to the morphism
condition of Theorem~\ref{thm:stabilization} on $\Tcat_a$.
That theorem gives admissibility of $\Tcat_a$, an autoequivalence
$\Fun|_{\Tcat_a}$, and
\[
 \Tcat_a^\perp=\ker\Fun^a,
 \qquad\Fun(\Tcat_a^\perp)\subseteq\Tcat_a^\perp.
\]
In particular, $\Fun^a$ annihilates the whole right perpendicular.

Let $\Tcat_{\Base}=\Psi^{-1}(\Tcat_a)\subseteq\mathcal D$.
Conjugating the adjoints of the inclusion by $\Psi$ gives both adjoints
of $\Tcat_{\Base}\hookrightarrow\mathcal D$. Preservation of all Hom
groups gives
$\Tcat_{\Base}^{\perp}=\Psi^{-1}(\Tcat_a^\perp)$.
Thus $\Fun_{\Base}|_{\Tcat_{\Base}}$ is an autoequivalence,
$\Fun_{\Base}$ preserves $\Tcat_{\Base}^{\perp}$, and
$\Fun_{\Base}^a(\Tcat_{\Base}^{\perp})=0$.
These are the hypotheses of Proposition~\ref{prop:two-sided-interface}
for the original $\Base$-bimodule $M$. It follows that
$\ExtAlg=\Base\ltimes M$ is Iwanaga--Gorenstein, proving the implication
from finite right injective dimension to finite left injective dimension.

\smallskip
\noindent\emph{The opposite-algebra implication.}
Write $M^{\mathrm{op}}$ for the $\Base^{\mathrm{op}}$-bimodule with
underlying vector space $M$ and actions
$r^{\mathrm{op}}\cdot m\cdot s^{\mathrm{op}}=smr$.
Then
\[
 \ExtAlg^{\mathrm{op}}\cong
 \Base^{\mathrm{op}}\ltimes M^{\mathrm{op}}.
\]
Vector-space duality is an exact contravariant equivalence between the
bounded derived categories of finite right modules over an algebra and
its opposite. Hence the composite
\[
 \Db(\modu\Base^{\mathrm{op}})
 \xrightarrow{\ \Ddual\ }\Db(\modu\Base)
 \xrightarrow{\ \Psi\ }\Db(\modu\Her)
 \xrightarrow{\ \Ddual\ }\Db(\modu\Her^{\mathrm{op}})
\]
is a covariant $\field$-linear triangle equivalence; its first and last
arrows are contravariant. The algebra $\Her^{\mathrm{op}}$ is hereditary:
for finite left $\Her$-modules $U',V'$, duality identifies their
$\operatorname{Ext}^2$ with
$\operatorname{Ext}_{\Her}^2(\Ddual V',\Ddual U')=0$.
Dimension shifting and projective covers, as above, give projective
dimension at most one. If $\idim({}_{\ExtAlg}\ExtAlg)<\infty$, then
$\ExtAlg^{\mathrm{op}}$ has finite right injective dimension. The
implication already proved applies to this opposite trivial extension
and yields finite left injective dimension for $\ExtAlg^{\mathrm{op}}$,
equivalently $\idim(\ExtAlg_{\ExtAlg})<\infty$.
\end{proof}

\bigskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}